\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Flooding fluctuations and hopcounts of the last arrivals on random regular graphs},
            pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\FF}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cU}{\mathcal U}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pto}{\xrightarrow{\mathrm p}}
\DeclareMathOperator{\Exp}{Exp}
\title{Flooding fluctuations and hopcounts of the last arrivals
       on random regular graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study first-passage percolation from a fixed vertex of a uniform
connected simple $d$-regular graph with independent exponential edge
lengths of mean one, for fixed $d\ge 3$. We determine the joint limit
of the arrival times at the last vertices reached and the numbers of
edges on their minimizing paths. After centering, the limiting times
form a Poisson process translated by $-(\log W)/(d-2)$, where $W$
is gamma distributed with shape $d/(d-2)$ and rate one. The normalized
hopcounts give independent standard normal marks, independent of all
the limiting times. We prove both vague convergence of the marked
process and joint convergence at every fixed number of leading ranks.
In particular, the flooding time has fluctuations given by the sum of
the random translation and an independent Gumbel variable divided by
$d$. The proof stops the exploration when the unseen vertices form a
large independent set and controls the empirical distribution of
depths among the remaining active half-edges.
\end{abstract}

\section{Introduction}

How long does it take to reach every vertex of a random regular graph
from a single source, and how many edges are traversed on the way to
the last vertices? For exponential edge lengths, reaching a typical
vertex takes about $(\log n)/(d-2)$ units of time. Reaching the last
one takes an additional $(\log n)/d$ units. We show that this extra
time leaves the leading order and the Gaussian fluctuations of the
hopcount unchanged. We also identify the dependence among the latest
arrival times. They share a random translation determined by the
initial growth from the source.

\subsection{Model and results}
Fix an integer $d\ge 3$ and let $n$ tend to infinity through integers
with $dn$ even. Let $G_n$ be uniform among connected simple
$d$-regular graphs on $[n]=\{1,\ldots,n\}$. Independently of $G_n$,
assign its edges independent $\Exp(1)$ lengths, where the parameter
denotes the rate. Write $T_v$ for the least total length of a path
from $1$ to $v$ and $H_v$ for the number of edges on the minimizing
path. Set $T_1=H_1=0$. Positive lengths reduce the minimization to
simple paths. Distinct simple paths starting at $1$ have distinct
edge sets, so their lengths are almost surely distinct by absolute
continuity. In particular, both the hopcounts and the ordering of
vertices by passage time are well defined.

All logarithms are natural. Put
\begin{equation}\label{eq:scales}
\begin{aligned}
 a&=d-2, & b_n&=\left(\frac1a+\frac1d\right)\log n
                         +\frac1a\log\frac da,\\
 c_n&=\frac{d-1}{a}\log n, & Z_v&=\frac{H_v-c_n}{\sqrt{c_n}}.
\end{aligned}
\end{equation}
Let $\phi(z)=(2\pi)^{-1/2}e^{-z^2/2}$. Write $v_{n,i}$ for the
vertex of rank $i$ in decreasing order of passage time among
$v\ne 1$.

\begin{theorem}\label{thm:main}
Let $W$ have the gamma distribution with shape $d/a$ and rate one,
with density $w^{d/a-1}e^{-w}/\Gamma(d/a)$ on $(0,\infty)$. Then
\[
 \Xi_n=\sum_{v\ne1}\delta_{(T_v-b_n,Z_v)}
       \ \Longrightarrow\ \Xi
\]
in distribution for the vague topology on locally finite point
measures on $\RR^2$. Conditional on $W$, the process $\Xi$ is Poisson
with intensity
\begin{equation}\label{eq:intensity}
 d\,W^{-d/a}e^{-d x}\,\dd x\,\phi(z)\,\dd z.
\end{equation}
Let $S_i=\sum_{j=1}^i Y_j$, where the $Y_j$ are rate-one
exponentials, and let the $Q_i$ be standard normals, with all these
variables mutually independent and independent of $W$. For every
fixed $k\ge1$,
\begin{equation}\label{eq:rank}
 \bigl(T_{v_{n,i}}-b_n,Z_{v_{n,i}}\bigr)_{i=1}^k
 \ \Longrightarrow\
 \left(-\frac{\log W}{a}-\frac{\log S_i}{d},Q_i\right)_{i=1}^k.
\end{equation}
The sequence on the right, extended to all $i\ge1$, lists the points
of $\Xi$ in decreasing order of the first coordinate.
\end{theorem}

\begin{corollary}\label{cor:flood}
The flooding time $\mathcal T_n=\max_{v\in[n]}T_v$ satisfies
\[
 \mathcal T_n-b_n\ \Longrightarrow\
 -\frac{\log W}{a}+\frac{G}{d},
 \qquad \PP(G\le x)=\exp(-e^{-x}),
\]
where $G$ is independent of $W$.
\end{corollary}
\begin{proof}
Take $i=1$ in \eqref{eq:rank} and use $G=-\log Y_1$.
\end{proof}

The rank assertion gives information beyond vague convergence, since
the mark of the last vertex could in principle escape every bounded
set. There is also a distinction between conditional and
unconditional counts. Above any fixed time $x$, the limiting count
has finite conditional mean $W^{-d/a}e^{-d x}$ almost surely. Its
unconditional mean is infinite, as is seen by integrating the gamma
density at zero.

\subsection{Relation to earlier work}
Amini, Draief and Lelarge~\cite[Theorem~2.1]{ADL} and Amini and
Lelarge~\cite[(1.6)]{AL} established the first-order flooding
asymptotics for classes of degree sequences. In the regular case
their results give $\mathcal T_n/\log n\pto 1/a+1/d$.
Mountford and Saliba~\cite{MS} treated more general edge-length
distributions with exponential tail decay. Van der
Hofstad~\cite[Open Problem~3.5]{Hofstad} asked for the fluctuations
of the weighted flooding time and diameter. Corollary~\ref{cor:flood}
answers the flooding question for fixed regular degree and exponential
lengths. The diameter involves a further maximization over the source.

For comparison, Janson's complete-graph flooding limit
\cite{Janson,Hofstad} is a sum of two independent standard Gumbels
when lengths are independent rate-one exponentials, time is multiplied
by $n$, and $2\log n$ is subtracted. The same law appears here in an
iterated limit.
Indeed, writing $W_d$ for $W$ to display its dependence on $d$,
we have $d/a\to1$ and $W_d\Rightarrow\Exp(1)$ as $d\to\infty$.
Consequently the fixed-$d$ limit of $d(\mathcal T_n-b_n)$,
namely $-(d/a)\log W_d+G$, tends to this sum as $d\to\infty$.

Salez~\cite{Salez} studied joint limits of recentered distances in
random regular networks. Bhamidi, van der Hofstad and
Hooghiemstra~\cite{BHH} studied passage times and hopcounts between
typical vertices, including several paths ranked by weight for the
same pair of endpoints. Daly, Schulte and Shneer~\cite{DSS}
proved a Cox process limit for the weights and hopcounts of light
paths between two typical vertices of a sparse Erd\H{o}s--R\'enyi
graph. In Theorem~\ref{thm:main} each destination contributes just
its minimizing path, and the ranking runs over destinations.

Bhamidi, van der Hofstad and
Komj\'athy~\cite{BHK} obtained a Gaussian generation profile for the
infected population at fixed offsets from the typical infection time.
At the times in Theorem~\ref{thm:main}, only a tight number of
vertices remain to be reached. Their depths cannot be read from a
limit for proportions of the whole population. Amini and
Peres~\cite{AP} maximized the hopcount over destinations. Here the
destinations are selected by their passage times.

\subsection{Proof strategy}
In Section~\ref{sec:explore} we expose a configuration model in
order of increasing distance.
At a deterministic pairing index $J$ there are still polynomially
many unseen vertices, but with high probability every edge incident
to one of them leads to a discovered vertex. Conditional on the
exploration and the matching, the remaining passage times measured
from this instant are independent exponentials of rate $d$.
The time at $J$ must therefore be estimated to additive accuracy
$o_{\PP}(1)$. In Section~\ref{sec:clock} a stopped martingale estimate
for the unseen count gives this accuracy and separates the random
contribution of the initial growth.

For the hopcounts the relevant population consists of the active
half-edges at $J$. In Section~\ref{sec:depths} we condition on which
steps discovered vertices and track the empirical characteristic
function of the depths in
this population. Collisions preserve its conditional mean. The
discovery steps give a product whose linear term can be evaluated
from the active counts alone. A variance estimate then allows us
to sample the last edges. We condition on simplicity in
Section~\ref{sec:condition} and order the remaining passage times in
Section~\ref{sec:limit}.

\section{Exploration and the unseen vertices}\label{sec:explore}

\subsection{Exponential clocks}
Under $\PP$, take a uniform perfect matching $\mathcal M$ of $N=dn$
labelled half-edges, $d$ at each vertex. For now we allow loops and
multiple edges. Start with vertex $1$ at time and depth zero. A
half-edge is active if its vertex has been discovered and its pair
is still unexposed. Each active half-edge carries the depth of its
vertex and starts an independent rate-one clock upon activation.

When a clock rings, expose the pair of the ringing half-edge and
remove both half-edges. If its partner was active, cancel the partner's
clock and call the step a collision. Otherwise discover the partner's
vertex, assign it depth one more than that of the ringing half-edge,
and activate its remaining $d-1$ half-edges. Stop when no active
half-edges remain.

To verify the passage times and hopcounts, fix $\mathcal M$. On a
non-loop edge use the edge length for the clock at the first endpoint
discovered. It can be sampled at that instant because it has not yet
been used. Any clock needed at the second endpoint is an independent
auxiliary clock. Use auxiliary clocks at both ends of a loop.
Once both endpoints are discovered, the edge can no longer make a
discovery. Thus the next discovery minimizes, over edges crossing to
the unseen set, the discovery time at the known endpoint plus the
edge length. Inductively each such proposal is attained by a path,
and every path to the unseen set costs at least the proposal at its
first crossing. This proves the assertion, including the depth of the
new vertex, throughout the source component.

Let $\FF_j$ record the ringing times, winning half-edges and exposed
pairs through step $j$, freezing the history after exhaustion. Even
given $\mathcal M$ and $\FF_j$, the residual active clocks are
independent rate-one exponentials. Indeed, for $A$ such clocks the
joint density for a specified winner, minimum $s>0$ and positive
remaining residuals $r_i$ is
\[
 e^{-As}\prod_{i=1}^{A-1}e^{-r_i}.
\]
Removing a partner and adding fresh clocks preserve the assertion by
induction. Equivalently, we can choose each winner uniformly among the
active half-edges and generate the holding times using independent
$\Exp(1)$ variables $E_j$, $j\ge0$, independent of the matching and
all discrete choices. Given $\FF_j$ alone, the remaining matching is
uniform, since neither the winner nor the holding time uses an
unexposed pair.

After $j$ steps let $t_j$ be the elapsed time, $U_j$ the number of
unseen vertices and $\cA_j$ the active set. Write
\[
 m_j=N-2j,\qquad A_j=|\cA_j|=m_j-dU_j.
\]
Initially $t_0=0$, $U_0=n-1$ and $A_0=d$. If $A_j>0$, let $D_j$
indicate a discovery at step $j+1$. Then
\begin{equation}\label{eq:dynamics}
\begin{aligned}
 \PP(D_j=1\mid\FF_j)&=\frac{dU_j}{m_j-1},
 & U_{j+1}&=U_j-D_j,\\
 A_{j+1}-A_j&=dD_j-2,
 & t_{j+1}-t_j&=\frac{E_j}{A_j}.
\end{aligned}
\end{equation}
We will also condition on the sequence of step types $(D_j)$ up to
a deterministic index. Given this sequence, a discovery removes a
uniform active half-edge and a collision removes a uniform pair of
active half-edges, conditionally on the past. Indeed, each type has
probability independent of the winner, and the probabilities of
future types depend only on the current counts, determined by the
types so far.

\subsection{A deterministic stopping index}
Choose
\begin{equation}\label{eq:cut}
 h=\lfloor n^{1/3}\rfloor,\quad
 \ell=n^{a/(4(d-1))},\quad
 J=\left\lfloor\frac N2\left(1-(\ell/n)^{2/d}\right)\right\rfloor,
 \quad \eta=(\log n)^{-2}.
\end{equation}
For $0\le j\le J$ define
\[
 q_j=\frac{m_j}{N},\qquad u_j=nq_j^{d/2},\qquad
 F_j=m_j-du_j=m_j(1-q_j^{a/2}).
\]
Here $u_j$ and $F_j$ will approximate the unseen and active counts.
The choice of $\ell$ in \eqref{eq:cut} gives
\begin{equation}\label{eq:small}
 m_J=N(\ell/n)^{2/d}+O(1),\qquad
 \frac{u_J}{\ell}=1+O(m_J^{-1}),\qquad
 \frac{\ell^2}{m_J}=O(n^{-a/(2d)}).
\end{equation}
Thus $\ell$ grows polynomially, while even its square is small
compared with the remaining number of half-edges. Constants in
asymptotic bounds may depend on $d$.

\begin{lemma}\label{lem:counts}
For some constant $C=C(d)$, the following event $\cB$ has probability
tending to one. The first $h$ steps are discoveries, the exploration
reaches $J$ with $A_J>0$, and
\begin{equation}\label{eq:good}
 \max_{h\le j\le J}\left|\frac{A_j}{F_j}-1\right|
       +\left|\frac{U_J}{\ell}-1\right|\le C\eta .
\end{equation}
\end{lemma}

\begin{proof}
Before the first collision, $A_i=d+ai$. The probability of a collision
in the first $h$ steps is at most
\[
 \sum_{i<h}\frac{d+ai-1}{m_i-1}=O(h^2/n)=o(1).
\]
Let $\tau$ be the exhaustion index capped at $J$. Define
\[
 P_j=\prod_{i=0}^{j-1}\left(1-\frac{d}{m_i-1}\right),
 \qquad M_j=\frac{U_{j\wedge\tau}}{P_{j\wedge\tau}},
 \qquad 0\le j\le J.
\]
For large $n$ every factor exceeds $1/2$. Its logarithm differs from
$(d/2)\log(m_{i+1}/m_i)$ by $O(m_i^{-2})$. Summing gives, uniformly,
\begin{equation}\label{eq:prod}
 P_j=q_j^{d/2}\bigl(1+O(m_j^{-1})\bigr).
\end{equation}
By \eqref{eq:dynamics}, $M_j$ is a martingale. On $\{i<\tau\}$ its
increment is $-(D_i-dU_i/(m_i-1))/P_{i+1}$, and it vanishes
after stopping. Since
$\EE[U_i\ind_{\{i<\tau\}}]\le P_i\EE M_i=(n-1)P_i$,
orthogonality and the Bernoulli variance bound give
\begin{equation}\label{eq:variance}
 \EE|M_j-M_0|^2
 \le n\sum_{i<j}\frac{P_i-P_{i+1}}{P_{i+1}^2}
 \le 2n(P_j^{-1}-1).
\end{equation}
The last inequality uses $P_i/P_{i+1}\le2$ and telescoping.
By the maximal inequality applied to $|M_i-M_0|^2$, division of
the right-hand side by $x^2$ bounds the probability of a deviation
of size at least $x$ anywhere through step $j$.

Put $r=\lfloor N/4\rfloor$. For $j\le r$, $P_j$ stays bounded
away from zero and $1-P_j=O(j/n)$, so \eqref{eq:variance} is $O(j)$.
For each $s=2^k h\le r$, $k\ge0$, the probability of a deviation
larger than $\eta s$ through step $\min(2s,r)$ is $O(1/(\eta^2s))$.
Summing gives $O(1/(\eta^2h))=o(1)$. Through step $J$ the probability
of a deviation larger than $\eta n$ is $O(1/(\eta^2 nP_J))=o(1)$,
since $nP_J\sim\ell$.

On the resulting event, for $j\le\tau$ we multiply the martingale
bounds by $P_j$ and use \eqref{eq:prod}. This yields
\[
 |U_j-u_j|\le
 \begin{cases}
  \eta j+O(1), & h\le j\le r,\\
  O(\eta u_j), & r<j\le J,
 \end{cases}
\]
where $m_J^{-1}=o(\eta)$. On the first range $F_j\asymp j$ by the
mean value theorem. On the second $F_j\asymp m_j$ and $du_j\le m_j$.
Thus $A_j/F_j=1+O(\eta)$ for $h\le j\le\tau$, including the stopping
index. On the event of the initial $h$ discoveries this precludes
exhaustion through $J$. The estimate for $u_J$ in \eqref{eq:small}
now gives \eqref{eq:good}.
\end{proof}

Let $\cC$ be the event that $\cB$ holds and no two half-edges of
unseen vertices are paired together at $J$. This excludes loops
there as well. Given $\FF_J$ on $\cB$, the expected number of such
pairs is
\begin{equation}\label{eq:independent}
 \binom{dU_J}{2}\frac1{m_J-1}=O(\ell^2/m_J)=o(1).
\end{equation}
Hence $\PP(\cC)\to1$. On $\cC$ each unseen vertex has all its
neighbours in the source component, so the graph is connected.
In what follows put $R=U_J$ on $\cB$ and $R=1$ elsewhere. Whenever
an exploration variable is undefined off the event on which it is
used, assign it an arbitrary fixed value there.

\section{The time at the stopping index}\label{sec:clock}

The maximum of $R$ independent rate-$d$ exponentials is centred at
$(\log R)/d$. We therefore retain this term when estimating $t_J$.
Define
\begin{equation}\label{eq:shift}
 L_n=t_J-b_n+\frac{\log R}{d},\qquad
 X_n=\sum_{i=0}^{h-1}\frac{E_i}{d+ai}-\frac{\log h}{a}.
\end{equation}

\begin{lemma}\label{lem:clock}
Uniformly on $\cB$,
\begin{align}
 \sum_{i=h}^{J-1} A_i^{-1}
  &=\frac1a\log\frac{N}{ah}+\frac1d\log\frac n\ell+o(1),
       \label{eq:sum}\\
 \sum_{i=h}^{J-1} A_i^{-2}
  &=O(h^{-1}+m_J^{-1}).\label{eq:squares}
\end{align}
Moreover, under $\PP$,
\begin{equation}\label{eq:early}
 L_n-X_n\pto0,\qquad X_n\ \Longrightarrow\ -\frac{\log W}{a}.
\end{equation}
\end{lemma}

\begin{proof}
The comparisons $F_i\asymp i$ up to $r$ and $F_i\asymp m_i$
thereafter prove \eqref{eq:squares} by \eqref{eq:good}. They also
give $\sum_{i=h}^{J-1}F_i^{-1}=O(\log n)$, so replacing $A_i$ by
$F_i$ in \eqref{eq:sum} costs $O(\eta\log n)=o(1)$.
As a function of real $i$, $F_i$ is concave, being linear minus a
positive multiple of $m_i^{d/2}$. Its reciprocal on $[h,J]$ has
total variation at most $1/F_h+1/F_J=o(1)$. This bounds the error
in replacing the sum by the integral
\[
 \int_h^J\frac{\dd y}{F_y}
 =\frac12\int_{q_J}^{q_h}\frac{\dd q}{q(1-q^{a/2})}
 =\frac1a\log\frac{q_J^{-a/2}-1}{q_h^{-a/2}-1}.
\]
The numerator is asymptotic to $(n/\ell)^{a/d}$ and the denominator
to $ah/N$, which proves \eqref{eq:sum}.

Given the step types through $J$ on $\cB$, the two sums in
\eqref{eq:sum} and \eqref{eq:squares} are the mean and variance of
$t_J-t_h$. Since $t_h=X_n+(\log h)/a$ there, we obtain
\[
 t_J=X_n+\frac1a\log\frac Na+\frac1d\log\frac n\ell+o_{\PP}(1).
\]
Using $N=dn$, $R/\ell\pto1$ and the centering in \eqref{eq:scales}
gives $L_n-X_n\pto0$.

For the limit law, put $\alpha=d/a$ and $V=e^{-aX_n}/h$.
Then $0<V\le1$ and, for every integer $p\ge0$,
\[
 \EE V^p=\prod_{i=0}^{h-1}\frac{\alpha+i}{\alpha+i+p}
 =\frac{\Gamma(\alpha+p)\Gamma(\alpha+h)}
        {\Gamma(\alpha)\Gamma(\alpha+h+p)}.
\]
These are the moments of a $\mathrm{Beta}(\alpha,h)$ variable and
determine its law by polynomial approximation on $[0,1]$. Thus $V$
has the law of $W/(W+V_h)$, where $V_h$ is an independent sum of $h$
rate-one exponentials, as follows by changing variables to ratio and
sum in the two gamma densities. Since $V_h/h\pto1$, we have
$e^{-aX_n}=hV\Rightarrow W$, proving \eqref{eq:early}.
\end{proof}

\section{Hopcounts of the unseen vertices}\label{sec:depths}

\subsection{The empirical depth distribution}
Write $K(e)$ for the depth carried by an active half-edge $e$.
The step from this half-edge to a new vertex adds one to the depth.
We include that step in the following characteristic function.

\begin{lemma}\label{lem:depth}
For each fixed $t\in\RR$,
\[
 \frac1{A_J}\sum_{e\in\cA_J}
 \exp\left(\ii t\,\frac{K(e)+1-c_n}{\sqrt{c_n}}\right)
 \ \pto\ e^{-t^2/2}.
\]
\end{lemma}

\begin{proof}
Condition on any sequence of types through $J$ belonging to $\cB$.
All bounds below are uniform over these sequences. Denote the
conditional expectation by $\EE_D$. Set
\[
 z=e^{\ii t/\sqrt{c_n}},\qquad
 M'_i=\frac1{A_i}\sum_{e\in\cA_i}z^{K(e)}.
\]
A collision removes two uniform entries and leaves the average
unchanged in expectation. A discovery replaces a uniform entry $x$
by $d-1$ copies of $zx$. It follows that
\begin{equation}\label{eq:factor}
 \EE_D(M'_{i+1}\mid\FF_i)=g_i M'_i,\qquad
 g_i=1+p_i(z-1),\qquad p_i=\frac{(d-1)D_i}{A_{i+1}}.
\end{equation}
Here $0\le p_i\le1$, so $|g_i|\le1$. Since $M'_0=1$, the mean of
$M'_J$ is $\prod_{i<J}g_i$.

We first show concentration about this mean. Write
$\Delta_i=M'_{i+1}-g_i M'_i$. Only a bounded number of terms of
modulus one change at a step, and the next count is fixed, so
$|\Delta_i|\le C_d/A_{i+1}$. A sharper estimate is needed while the
active set is small. For $i<h$ all depths lie in $[0,i]$ and a
discovery gives
\[
 \Delta_i=\frac{((d-1)z-1)(x-M'_i)}{A_{i+1}},
 \qquad
 |\Delta_i|\le\frac{C_{d,t}\,i}{\sqrt{c_n}\,A_{i+1}},
\]
using $|z^j-z^k|\le |t||j-k|/\sqrt{c_n}$. Iterating
\eqref{eq:factor} gives
\[
 M'_J-\EE_D M'_J=\sum_{i=0}^{J-1}\Delta_i
                       \prod_{j=i+1}^{J-1}g_j.
\]
The differences are orthogonal in complex $L^2$ and the products
are deterministic under the conditioning. Split the sum at
$b=\lfloor\sqrt{c_n}\rfloor$ and $h$. Using $A_i=d+ai$ up to $h$,
then \eqref{eq:squares} and $A_J\asymp m_J$, gives
\begin{equation}\label{eq:depthvar}
 \EE_D|M'_J-\EE_D M'_J|^2
 \le C_{d,t}\left(\frac b{c_n}+\frac1b+\frac1h+\frac1{m_J}\right)
 =o(1).
\end{equation}

We next evaluate the product. Lemma~\ref{lem:clock} and summation
over the initial discoveries give
\begin{equation}\label{eq:fullsum}
 \sum_{i<J}\frac1{A_i}
  =\frac1a\log n+\frac1d\log\frac n\ell+O(1),
 \qquad
 \sum_{i<J}\frac1{A_i^2}=O(1).
\end{equation}
The increments $A_{i+1}-A_i$ are bounded, and $A_{i+1}/A_i$ is
bounded away from zero. We may therefore replace $1/A_{i+1}$ by
$1/A_i$ and $(A_{i+1}-A_i)/A_i$ by $\log(A_{i+1}/A_i)$ at cost
$O(A_i^{-2})$ per step. Since $dD_i=A_{i+1}-A_i+2$, this yields
\begin{align*}
 \sum_{i<J}p_i
 &=\frac{d-1}{d}\left(\log\frac{A_J}{d}
                          +2\sum_{i<J}\frac1{A_i}\right)+O(1)\\
 &=\frac{d-1}{d}\left(1+\frac2a\right)\log n+O(1)
   =c_n+O(1).
\end{align*}
Indeed $A_J\sim m_J$ implies
$\log(A_J/d)=\log n-(2/d)\log(n/\ell)+o(1)$. The contribution of
$\log(n/\ell)$ to the elapsed time thus cancels in the depth
calculation. Also $\sum_{i<J}p_i^2=O(1)$ by \eqref{eq:fullsum}.
Expanding the logarithm near one, we get
\[
 \sum_{i<J}\log g_i
 =(z-1)(c_n+O(1))+O(|z-1|^2)
 =\ii t\sqrt{c_n}-t^2/2+o(1).
\]
Multiplying $M'_J$ by $z e^{-\ii t\sqrt{c_n}}$ and using
\eqref{eq:depthvar} proves the assertion conditionally, uniformly on
$\cB$. Lemma~\ref{lem:counts} removes the conditioning.
\end{proof}

\subsection{The last edge}
On $\cC$ write $\cU$ for the set of $R$ unseen vertices at $J$.
Given $\mathcal M$ and $\FF_J$, each $v\in\cU$ has a set of $d$
active partners, one for each of its half-edges. These sets of
partners are disjoint, even if some partners belong to the same
discovered vertex. Until the first ring in the set for $v$, no
half-edge in that set can be removed, since its partner at $v$
is still inactive. Thus, writing $B_v$ for the minimum of the $d$
residual clocks and $I_v$ for the winning active half-edge, we have
\begin{equation}\label{eq:last}
 T_v=t_J+B_v,\qquad
 Z_v=\frac{K(I_v)+1-c_n}{\sqrt{c_n}}.
\end{equation}
By the residual-clock property, given $\mathcal M$ and $\FF_J$
on $\cC$, the $B_v$ are independent $\Exp(d)$ variables. They are
independent of the $I_v$, which are independent uniform choices
from their respective sets.

\begin{lemma}\label{lem:marks}
On $\cC$ put $\widehat\mu_n(t)=R^{-1}\sum_{v\in\cU}e^{\ii t Z_v}$
and set it to zero elsewhere. For each fixed $t\in\RR$,
\[
 \widehat\mu_n(t)\ \pto\ e^{-t^2/2}.
\]
\end{lemma}

\begin{proof}
Now condition only on $\FF_J$ and $\cC$. The matching sends the
$dR$ unseen half-edges to a uniform injection into $\cA_J$,
since every injection admits the same number of completions on the
other active half-edges. To choose the $I_v$ we can first select one
uniform half-edge at each unseen vertex independently of the injection
and then take the images. These images form a uniform sample without
replacement from $\cA_J$.

The conditional mean of $\widehat\mu_n(t)$ is therefore the average
in Lemma~\ref{lem:depth}. Its conditional variance is at most $1/R$.
Indeed, for two distinct draws from the population of complex numbers
in that lemma, the covariance with conjugation is
$-\sigma^2/(A_J-1)$, where $\sigma^2\le1$ is the population variance.
This follows by summing the products of centred entries over distinct
indices, since the centred entries sum to zero. The result follows
from Lemma~\ref{lem:depth}, $R\pto\infty$ and $\PP(\cC)\to1$.
\end{proof}

\section{Conditioning on the graph}\label{sec:condition}

Let $\cD$ denote the event that the multigraph of $\mathcal M$ is
simple and connected. We give the short counting argument for the
probability of this event to make the conditioning step explicit.

\begin{lemma}\label{lem:simple}
We have $\PP(\cD)\to\exp(-(d^2-1)/4)$.
\end{lemma}

\begin{proof}
Let $V$ count loops and unordered pairs of parallel non-loop edges,
with each occurrence specified by its half-edge pairs. The numbers
of possible patterns of the two kinds are respectively
\[
 n\binom d2,\qquad 2\binom n2\binom d2^2.
\]
Prescribing $e$ disjoint pairs has probability
$\prod_{j=0}^{e-1}(N-2j-1)^{-1}$. The expected counts therefore tend
to $\lambda_1=(d-1)/2$ and $\lambda_2=(d-1)^2/4$.

For fixed $p$, expand the factorial moment
$\EE[V(V-1)\cdots(V-p+1)]$ over ordered lists of distinct patterns.
For any prescribed order of $b$ loops and $p-b$ double edges, lists
on disjoint vertex sets contribute
$\lambda_1^b\lambda_2^{p-b}+o(1)$. Indeed, excluding at most $2p$
previously used vertices changes each pattern count by a relative
$O(1/n)$, and the matching probability is asymptotic to
$N^{-(2p-b)}$.

Conflicting prescriptions have probability zero. For any compatible
union with $v$ vertices and $e$ distinct edges, every component
contains a cycle. If two patterns overlap in a vertex, one component
contains two distinct cycles, even if they share an edge. A spanning
tree with just one additional edge has only one cycle, allowing loops
and cycles of length two. Hence $e\ge v+1$ for an overlapping list.
There are finitely many union types for fixed $p,d$, each with
$O(n^v)$ embeddings including the half-edge choices. Their total
contribution is $O(n^{-1})$.

The factorial moment thus tends to $(\lambda_1+\lambda_2)^p$.
Odd and even truncations of inclusion-exclusion bound $\PP(V=0)$
from below and above. First letting $n$ and then the truncation
order tend to infinity gives the simplicity probability limit
$e^{-\lambda_1-\lambda_2}$. Connectivity holds with probability
tending to one by \eqref{eq:independent} and Lemma~\ref{lem:counts}.
\end{proof}

Under $\PP_*=\PP(\,\cdot\mid\cD)$ we obtain the model of
Theorem~\ref{thm:main}. Each eligible graph has $(d!)^n$ assignments
of its incident edges to labelled half-edges, and the edge lengths
are independent of the graph. By Lemma~\ref{lem:simple} the bound
$\PP_*(E)\le\PP(E)/\PP(\cD)$ transfers all estimates in probability,
in particular Lemma~\ref{lem:marks}, $R/\ell\pto1$ and
$L_n-X_n\pto0$. To transfer the distributional limit in
\eqref{eq:early}, we use that $X_n$ depends only on the $E_i$,
which are independent of $\mathcal M$. Its law is therefore
unchanged under $\PP_*$. It follows that
\begin{equation}\label{eq:understar}
 L_n\ \Longrightarrow\ L=-\frac{\log W}{a},\qquad
 t_J-b_n=L_n-\frac{\log R}{d}\ \pto\ -\infty.
\end{equation}
In particular all vertices discovered by $J$ leave every fixed
bounded time interval after centering.

The uniform injection used in Lemma~\ref{lem:marks} was needed only
under $\PP$. Under $\PP_*$, the residual-clock description in
\eqref{eq:last} still holds given $\mathcal M$ and $\FF_J$ on
$\cC$, since $\cD$ is determined by $\mathcal M$.

\section{Ordered arrivals and vague convergence}\label{sec:limit}

\subsection{Joint convergence at fixed ranks}
Work under $\PP_*$ and further condition on $\cC$. This changes
probabilities by at most $\PP_*(\cC^c)=o(1)$ and preserves the
limits already obtained. For fixed $k$ and large $n$, $R\ge k$
on $\cC$. The $R$ unseen vertices at $J$ are exactly the last $R$
vertices to arrive.

Let $\mathcal H$ be generated by $\mathcal M$, $\FF_J$ and the
choices $(I_v)_{v\in\cU}$. In particular $L_n$, $R$ and all the
marks of the unseen vertices are $\mathcal H$-measurable.
By \eqref{eq:last}, given $\mathcal H$ the variables
\[
 s_v=R e^{-dB_v},\qquad v\in\cU,
\]
are independent uniforms on $(0,R)$. Write $s_{(1)}<\cdots<s_{(R)}$
for their order statistics. The corresponding permutation of $\cU$
is uniform and independent of the order statistics, conditionally on
$\mathcal H$. Increasing order in $s_v$ gives decreasing order in
$T_v$, and the definition \eqref{eq:shift} gives
\begin{equation}\label{eq:transform}
 T_{v_{n,i}}-b_n=L_n-\frac1d\log s_{(i)},\qquad 1\le i\le R .
\end{equation}

For $R=r$, the conditional law of the ordered values is that of
\[
 \left(\frac{rS_i}{S_{r+1}}\right)_{i=1}^r
\]
with fresh rate-one exponential increments. Indeed, the joint density
of the partial sums is $e^{-u}$ on $0<S_1<\cdots<S_r<u=S_{r+1}$.
Dividing the first $r$ coordinates by $u$ and integrating $u^re^{-u}$
over $u>0$ gives density $r!$ on the ordered unit simplex. Since
$S_{r+1}/r\to1$ almost surely, the first $k$ coordinates converge
in law as $r\to\infty$ to $(S_i)_{i=1}^k$.

The corresponding $k$ marks are sampled without replacement from the
$R$ marks in $\cU$. The total variation distance to sampling with
replacement is at most $\binom{k}{2}/R$, by coupling until the first
repeated index. With replacement the conditional characteristic
function at $\theta\in\RR^k$ is
\[
 \prod_{i=1}^k\widehat\mu_n(\theta_i)
 \ \pto\ \exp\left(-\frac12\sum_{i=1}^k\theta_i^2\right)
\]
by Lemma~\ref{lem:marks} and Section~\ref{sec:condition}.

Since $R\pto\infty$, conditional independence now gives pointwise
convergence in probability of the joint conditional characteristic
function of $(s_{(i)},Z_{v_{n,i}})_{i=1}^k$ to that of
$(S_i,Q_i)_{i=1}^k$. This limit is deterministic. The convergence
also holds in $L^1$ by boundedness. Multiplying by
$e^{\ii tL_n}$ and averaging therefore gives, by
\eqref{eq:understar} and the continuity theorem,
\[
 \left(L_n,(s_{(i)},Z_{v_{n,i}})_{i=1}^k\right)
 \ \Longrightarrow\
 \left(L,(S_i,Q_i)_{i=1}^k\right)
\]
with $L$ independent of the entire limiting vector of values and
marks. The logarithm is continuous at the positive $S_i$, so
\eqref{eq:transform} proves \eqref{eq:rank}. Removing the conditioning
on $\cC$ gives the same conclusion under $\PP_*$.

\subsection{Identification of the process}
On a common probability space with the variables of
Theorem~\ref{thm:main}, set
\[
 \xi_i=L-\frac1d\log S_i,\qquad
 \Xi=\sum_{i\ge1}\delta_{(\xi_i,Q_i)} .
\]
Since $S_i\to\infty$ almost surely, $\xi_i$ decreases to $-\infty$,
which gives local finiteness. To check the Poisson representation,
fix $u>0$. The density of exactly $j$ arrivals by $u$ at ordered
locations $0<s_1<\cdots<s_j<u$ is $e^{-u}$, obtained by multiplying
the exponential increment densities by the survival probability
from $s_j$ to $u$. The count is thus Poisson with mean $u$ and,
given the count, the unordered locations are uniform independent
points in $(0,u)$ with independent standard normal marks.
Multinomial splitting gives independent Poisson counts on disjoint
Borel subsets of $(0,u)\times\RR$ with intensity
$\dd s\,\phi(z)\,\dd z$. Letting $u$ increase gives this law on the
whole positive half-line with marks. Conditional on $W$, change
variables by
\[
 s=e^{d(L-x)}=W^{-d/a}e^{-d x}.
\]
The absolute Jacobian yields \eqref{eq:intensity}, proving that
$\Xi$ is the stated Cox process.

\subsection{Passage from ranks to the full process}
We give the truncation argument because it avoids any moment
assumption on the random intensity. Choose a countable collection
$(f_j)_{j\ge1}$ in $C_c(\RR^2)$ containing a uniformly dense
family in the space of continuous functions supported in each
box $[-m,m]^2$, $m\ge1$. Include nonnegative continuous cutoffs
equal to one on each box and supported in the next. With
$\mu(f)=\int f\,\dd\mu$, a metric for the vague topology is
\[
 \rho(\mu,\nu)=\sum_{j\ge1}2^{-j}
            \min\{1,|\mu(f_j)-\nu(f_j)|\}.
\]
Indeed, convergence of these integrals bounds masses on each box
by the cutoff integrals, so uniform approximation gives convergence
against every compactly supported continuous function. The same
approximation gives separation, and the series tails are uniformly
small in the converse direction.

Write $\Xi_n^{[k]}$ and $\Xi^{[k]}$ for restriction to the first $k$
ranks. For fixed $k$, \eqref{eq:rank} and continuity of the map from
a finite list of points to its counting measure give
$\Xi_n^{[k]}\Rightarrow\Xi^{[k]}$. For fixed $m$ choose $x_0$ strictly
below the first-coordinate supports of $f_1,\ldots,f_m$. Then
\[
 \rho(\Xi_n,\Xi_n^{[k]})
 \le 2^{-m}+\ind_{\{T_{v_{n,k+1}}-b_n>x_0\}},
\]
and the same bound holds in the limit with $\xi_{k+1}$ in the
indicator. By \eqref{eq:rank} and continuity of the law of $\xi_{k+1}$,
the probability in the finite graph tends to $\PP(\xi_{k+1}>x_0)$,
which vanishes as $k\to\infty$. Hence for any bounded
$1$-Lipschitz function $f$ of the point measure,
\[
 \limsup_{n\to\infty}
 \left|\EE_* f(\Xi_n)-\EE f(\Xi)\right|
 \le 2^{1-m}+2\PP(\xi_{k+1}>x_0).
\]
Here $\EE_*$ denotes expectation under $\PP_*$. Letting first $k$
and then $m$ tend to infinity proves weak convergence in the vague
topology and completes the proof of Theorem~\ref{thm:main}.
\hfill$\square$

\bibliographystyle{plain}
\bibliography{refs}
\end{document}